\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[letterpaper,textwidth=400pt,textheight=650pt,centering]{geometry}
\usepackage{enumitem}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={On a hereditarily collectionwise normal submetrizable screenable Dowker space},
  pdfauthor={Hinata Sugawara},pdfsubject={General topology and set-theoretic topology}}
\setlist[enumerate]{label=\textup{(\arabic*)},leftmargin=2.6em,topsep=4pt,itemsep=2pt}
\newtheorem*{problem}{Problem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{mainthm}[theorem]{Main Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{completeness}[theorem]{Completeness Lemma}
\newtheorem{reflection}[theorem]{Reflection Lemma}
\newtheorem{homogeneity}[theorem]{Homogeneity Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\cc}{\mathfrak c}
\newcommand{\R}{\mathcal R}
\newcommand{\T}{\mathcal T}
\newcommand{\W}{\mathbb W}
\newcommand{\rest}{\mathbin{\upharpoonright}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\stage}[1]{\par\medskip\noindent\textbf{#1}\ }
\newcommand{\case}[1]{\par\smallskip\noindent\textbf{#1}\ }
\newcommand{\subcase}[1]{\par\smallskip\hangindent=1.5em\hangafter=0\noindent\textbf{#1}\ }
\newcommand{\inclaim}[1]{\par\smallskip\noindent\textbf{#1}\ }
\newcommand{\inproof}[1]{\par\smallskip\noindent\emph{#1}\ }
\DeclareMathOperator{\dom}{dom}
\title[A submetrizable screenable Dowker space]%
{On a hereditarily collectionwise normal\\
submetrizable screenable Dowker space}
\author{Hinata Sugawara}
\email{sugawara.hinata.tkb\_em@u.tsukuba.ac.jp}
\urladdr{https://orcid.org/0009-0001-8399-3778}
\date{January 2, 2027}
\begin{document}
\begin{abstract}
We construct, in $\mathsf{ZFC}$, a screenable, submetrizable Dowker
space. This answers a question of P.~J. Nyikos. The space is
hereditarily collectionwise normal, hereditarily screenable and
$\sigma$-relatively discrete, and it has the cardinality of the
continuum. It is obtained from the Cantor space by refining the usual
topology with the technique of Z.~T. Balogh.
\end{abstract}
\maketitle

\section{Introduction}

We shall be concerned with the following problem of P.~J. Nyikos (see \cite[\S7, Problem~7]{NyS}).

\begin{problem}[Nyikos]
Is there a screenable, submetrizable Dowker space?
\end{problem}

A \emph{Dowker space} is a normal space which is not countably paracompact. A space is
called \emph{screenable} if every open cover of it has an open refinement which is the
union of countably many collections of pairwise disjoint sets, and \emph{submetrizable} if
it has a coarser metrizable topology. We answer the above problem in the affirmative. In
fact, we prove a stronger result, in which the space is also
\emph{$\sigma$-relatively discrete}, that is, the union of countably many discrete subspaces.

\begin{mainthm}\label{main}
In $\mathsf{ZFC}$, there is a hereditarily collectionwise normal,
submetrizable, $\sigma$-relatively discrete, hereditarily screenable
Dowker space of cardinality $\cc$.
\end{mainthm}

Submetrizable Dowker spaces were constructed by I.~Juh\'asz, K.~Kunen and M.~E. Rudin
\cite[\S2]{JKR} under $\mathsf{CH}$ and by Z.~Li \cite[Theorem~1.1]{Li} in $\mathsf{ZFC}$.
Screenable Dowker spaces were constructed by Rudin \cite{Ru83} under $V=L$ and by
Z.~T. Balogh \cite[Theorem~I]{B98} in $\mathsf{ZFC}$. The space in \cite[Main Theorem]{Su} is
a hereditarily collectionwise normal, $\sigma$-relatively discrete, hereditarily
screenable Dowker space, but it is not submetrizable \cite[Proposition~A.1]{Su}. Our space
has all the properties asked for in \cite[\S7, Problems~5--8]{NyS}. Problem~6 was answered
earlier in \cite{Li}, and Problems~5 and~8 in \cite{Su}.

After his first Dowker space \cite{B96}, Balogh developed a technique for constructing Dowker
spaces in \cite{B98} and \cite{B01}. We use this technique, a plain version of which is given
in \cite{B03}. See also H.~Ohta and T.~Yorioka \cite{OY} and M.~Kurosaki \cite{K22}. In
\cite{B03}, the set of points is $\cc\times\omega$, and the space is made normal in $2^{\cc}$
steps so that, for any countably many steps, there is a $\beta<\cc$ such that in each of
them all the points $\langle\beta,n\rangle$ $(n<\omega)$ are put into the same open set.
Here, we refine the usual topology of the Cantor space, and we replace the point
$\langle\beta,n\rangle$ with a set $X_{\beta,n}$ whose intersection with every nonempty open
set of the Cantor space is nonmeager. Since disjoint closed sets of the Cantor space have
to be separated, we can require only locally in the Cantor space that the points of
$\bigcup_{n<\omega}X_{\beta,n}$ be put into the same open set, and we also allow a meager
set of exceptions.

\medskip\noindent\textbf{Notation and terminology.}
All spaces are assumed to be $T_1$. We use standard notation. In particular, an ordinal is
the set of all smaller ordinals, $\cc$ is the cardinality of the continuum, $[A]^\kappa$ and
$[A]^{<\kappa}$ are the collections of all subsets of $A$ of cardinality $\kappa$ and of
cardinality less than $\kappa$, respectively, and $\dom(g)$ is the domain of a function $g$.
Countable sets may be finite. A subset of a space is \emph{meager} if it is the union of
countably many nowhere dense sets, and \emph{nonmeager} otherwise. A space is
\emph{collectionwise normal} if, for every discrete collection $\{F_i:i\in I\}$ of closed
sets, there are pairwise disjoint open sets $V_i$ $(i\in I)$ with $F_i\subset V_i$. A space $X$
has \emph{property D} if for every increasing sequence $\langle U_n\rangle_{n<\omega}$ of open
sets with $\bigcup_{n<\omega}U_n=X$ there are closed sets $Z_n\subset U_n$ $(n<\omega)$ with
$\bigcup_{n<\omega}Z_n=X$. Taking complements in \cite[Theorem~2, (a), (d)]{D}, we obtain the
following result of C.~H. Dowker.

\begin{theorem}\label{dowker}
A normal space $X$ is countably paracompact if and only if it has property D.
\end{theorem}

\section{The construction of \texorpdfstring{$X$}{X}}\label{construct}

Let $X=2^\omega$ be the Cantor space, let $\R$ be its usual topology, and let
$\mathcal Q$ be a countable base for $\R$ consisting of nonempty sets.
We will define a topology $\T$ on $X$ which is finer than $\R$.
Topological notions such as open, closure, continuous and meager refer to
$\R$ unless otherwise stated. A subset of $X$ is called \emph{everywhere nonmeager}
if its intersection with every nonempty open set is nonmeager.

\begin{lemma}\label{partition}
$X$ has a partition $\{X_{\beta,n}:\beta<\cc,\ n<\omega\}$ into
everywhere nonmeager sets.
\end{lemma}

\begin{proof}
There are $\cc$ many triples $\langle\beta,n,E\rangle$ such that
$\beta<\cc$, $n<\omega$ and $E$ is a nonmeager $G_\delta$ set. Every such
$E$ is an uncountable $G_\delta$ set, and hence $|E|=\cc$. Thus, by induction
of length $\cc$, we can pick distinct points $x_{\beta,n,E}\in E$ for all these
triples. Let $X_{\beta,n}$ contain all the points $x_{\beta,n,E}$, and
distribute the remaining points of $X$ arbitrarily. Suppose indirectly that
$X_{\beta,n}\cap G$ is meager for some nonempty open set $G$. Take a meager
$F_\sigma$ set $F$ with $X_{\beta,n}\cap G\subset F$. Then $E=G\setminus F$ is
a nonmeager $G_\delta$ set disjoint from $X_{\beta,n}$, which contradicts
$x_{\beta,n,E}\in E\cap X_{\beta,n}$.
\end{proof}

Compare the use of Borel sets of positive measure in \cite[\S2, (2)]{Li}. We
fix a partition as in Lemma~\ref{partition}. For $n<\omega$ and
$\beta<\cc$, let
\[
 L_n=\bigcup_{\beta<\cc}X_{\beta,n},\qquad
 \W_n=\bigcup_{k<n}L_k,\qquad
 C_\beta=\bigcup_{n<\omega}X_{\beta,n}.
\]
We call $L_n$ the $n$th \emph{level} of $X$.

\begin{definition}\label{candidatelist}
By a \emph{candidate list}, we mean a pair
$S=\langle O,\langle F^\rho\rangle_{\rho<\cc}\rangle$, where $O\subset X$ and the sets
$F^\rho$ $(\rho<\cc)$ are pairwise disjoint subsets of $O$.
For such an $S$ and $\rho<\cc$, let $U^\rho=O\setminus\bigcup_{\sigma\ne\rho}F^\sigma$.
For $A\subset X$, let
$S\rest A=\langle O\cap A,\langle F^\rho\cap A\rangle_{\rho<\cc}\rangle$ and
$\mathcal S_A=\{S\rest A:S\text{ is a candidate list}\}$.
\end{definition}

A candidate list is a candidate for a discrete collection of closed sets which has to be
separated in order to make $X$ hereditarily collectionwise normal: with respect to any
topology on $X$, all the $U^\rho$ are open if and only if $O$ is open and
$\{F^\rho:\rho<\cc\}$ is a discrete collection of closed sets in the subspace $O$. In
\cite[\S1]{B01}, it is called a type~I sequence. A point of $F^\rho$ belongs only to
$U^\rho$, and a point of $O\setminus\bigcup_{\rho<\cc}F^\rho$ belongs to all the
$U^\rho$. Hence $\bigcup_{\rho<\cc}U^\rho=O$, and a point which belongs to two of the
$U^\rho$ belongs to all of them. The sets $U^\rho$ take the place of the covering pairs
of \cite{B03}.

\begin{definition}\label{control}
A pair $\langle A,d\rangle$ is a \emph{control pair} if
\begin{enumerate}[label=\textup{($\mathrm{C}_{\arabic*}$)}]
\item $A\in[X]^\omega$,
\item $d$ is a function such that $\dom(d)$ is a countable subset of
$\mathcal S_A$, and
\item for every $s\in\dom(d)$, $d(s)$ is a continuous function from an open
subset of $X$ into the discrete space $\cc$.
\end{enumerate}
\end{definition}

In \cite[Definition~1.1]{B98}, the values of $d$ are elements of $\cc$. Here, they are
functions defined on open sets.

If $A\in[X]^\omega$, then an element of $\mathcal S_A$ is determined by
deciding, for each $x\in A$, whether $x\in O$ and which $F^\rho$, if any, contains $x$,
and there are $\cc$ many possibilities for each $x$. A function as in ($\mathrm{C}_3$)
is the union of countably many constant functions defined on members of
$\mathcal Q$. Since $\cc^\omega=\cc$, the number of control pairs is $\cc$.
Let $\langle\langle A_\beta,d_\beta\rangle\rangle_{\beta<\cc}$ be a list of
all control pairs.

Now we construct the topology $\T$. There are $2^{\cc}$ many candidate lists. Let
$\langle S_\xi\rangle_{\xi<2^{\cc}}$ enumerate all of them, each $2^{\cc}$ many times. Let
$S_\xi=\langle O_\xi,\langle F_\xi^\rho\rangle_{\rho<\cc}\rangle$, and let
$U_\xi^\rho=O_\xi\setminus\bigcup_{\sigma\ne\rho}F_\xi^\sigma$. By transfinite induction, we define
collections $\mathcal B_\xi$ $(\xi\le2^{\cc})$ of subsets of $X$, a set
$H\subset2^{\cc}$ and functions $f_\xi:O_\xi\to\cc$ $(\xi\in H)$. Let $\T_\xi$ be
the topology on $X$ which has $\mathcal B_\xi$ as a subbase. A member of $\T_\xi$
is called a \emph{$\xi$-open} set.

\stage{Initial stage.} Let
\[
 \mathcal B_0=\R\cup\bigl\{\W_n\cup\{x\}:n<\omega,\ x\in L_n\bigr\}.
\]

\stage{Successor stage.} Let $\xi<2^{\cc}$, and suppose that $\mathcal B_\xi$ has
been defined and that, for every $\eta<\xi$, it has been decided whether $\eta\in H$.
We decide whether $\xi\in H$, and define $\mathcal B_{\xi+1}$.

\case{Case 1.} Suppose that $U_\xi^\rho$ is $\xi$-open for every $\rho<\cc$ and
that there is no $\eta\in H\cap\xi$ with $S_\eta=S_\xi$. Then $\xi\in H$. In this
case, we define $f_\xi(x)$ for every $x\in O_\xi$. Let $\beta$ be the element of $\cc$
with $x\in C_\beta$.

\subcase{Subcase 1.1.} Suppose that $x\in F_\xi^\rho$ for some $\rho<\cc$. Then let
$f_\xi(x)=\rho$.

\subcase{Subcase 1.2.} Suppose that $x\notin\bigcup_{\rho<\cc}F_\xi^\rho$,
$S_\xi\rest A_\beta\in\dom(d_\beta)$ and
$x\in\dom(d_\beta(S_\xi\rest A_\beta))$. Then let
$f_\xi(x)=d_\beta(S_\xi\rest A_\beta)(x)$.

\subcase{Subcase 1.3.} Neither Subcase~1.1 nor Subcase~1.2 applies. Then let
$f_\xi(x)=0$.

\smallskip\noindent
Let $B_\xi^\rho=\{x\in O_\xi:f_\xi(x)=\rho\}$ for every $\rho<\cc$, and let
$\mathcal B_{\xi+1}=\mathcal B_\xi\cup\{B_\xi^\rho:\rho<\cc\}$.

\case{Case 2.} Not Case 1. Then $\xi\notin H$, and let
$\mathcal B_{\xi+1}=\mathcal B_\xi$.

\stage{Limit stage.} Let $\xi\le2^{\cc}$ be a limit ordinal, and suppose that
$\mathcal B_\eta$ has been defined for every $\eta<\xi$. Let
$\mathcal B_\xi=\bigcup_{\eta<\xi}\mathcal B_\eta$.

\medskip
Let $\T=\T_{2^{\cc}}$. Then $\bigcup_{\xi<2^{\cc}}\T_\xi$ is a base for $\T$. In this
paper, we call $\T$ the \emph{Balogh limit} of the increasing sequence
$\langle\T_\xi\rangle_{\xi<2^{\cc}}$.
This completes the definition of our space. By the space $X$, we mean $X$ with the
topology $\T$. Notions such as open and meager, however, still refer to $\R$, except in
Section~\ref{sep}. The notation $f_\xi(x)$ follows \cite[\S2]{K22}. By the above
definition,
\begin{equation}\label{subbase}
 \mathcal B_\xi=\mathcal B_0\cup\{B_\eta^\rho:\eta\in H\cap\xi,\ \rho<\cc\}
 \quad\text{for every }\xi\le2^{\cc}.
\end{equation}
The first two of the following claims are also clear from the construction.

\begin{claim}\label{distinct}
If $\xi,\eta\in H$ and $\xi\ne\eta$, then $S_\xi\ne S_\eta$.
\end{claim}

\begin{claim}\label{values}
Let $\xi\in H$.
\begin{enumerate}
\item The sets $B_\xi^\rho$ $(\rho<\cc)$ are pairwise disjoint,
$\bigcup_{\rho<\cc}B_\xi^\rho=O_\xi$, and $F_\xi^\rho\subset B_\xi^\rho\subset U_\xi^\rho$
for every $\rho<\cc$.
\item If $x\in C_\beta\cap U_\xi^\rho$, $S_\xi\rest A_\beta\in\dom(d_\beta)$ and
$d_\beta(S_\xi\rest A_\beta)(x)=\rho$, then $x\in B_\xi^\rho$.
\end{enumerate}
\end{claim}

\begin{claim}\label{listed}
If $S=\langle O,\langle F^\rho\rangle_{\rho<\cc}\rangle$ is a candidate list and $U^\rho$ is
$\T$-open for every $\rho<\cc$, then $S=S_\xi$ for some $\xi\in H$.
\end{claim}

\begin{proof}
Every $U^\rho$ is a union of at most $\cc$ many members of the base
$\bigcup_{\xi<2^{\cc}}\T_\xi$ for $\T$. Since $\operatorname{cf}(2^{\cc})>\cc$, there is a
$\zeta<2^{\cc}$ such that every $U^\rho$ is $\xi$-open whenever
$\zeta\le\xi<2^{\cc}$. Since $S$ is listed $2^{\cc}$ many times, there is a
$\xi<2^{\cc}$ such that $S_\xi=S$ and $U_\xi^\rho$ is $\xi$-open for every
$\rho<\cc$. Take the smallest such $\xi$. If $\eta\in H\cap\xi$, then $U_\eta^\rho$ is
$\eta$-open for every $\rho<\cc$, and hence $S_\eta\ne S$. Therefore $\xi\in H$.
\end{proof}

\section{\texorpdfstring{$X$}{X} is hereditarily collectionwise normal and
hereditarily screenable}\label{sep}

In this section, unlike in the rest of the paper, topological notions refer to the Balogh
limit $\T$.

\begin{proposition}\label{basic}
$X$ is submetrizable and $\sigma$-relatively discrete.
\end{proposition}

\begin{proof}
Since $\R\subset\T$, $X$ is $T_1$ and submetrizable. If $x\in L_n$, then
$\W_n\cup\{x\}$ is an open set which meets $L_n$ only in $x$. Hence each $L_n$
is a discrete subspace of $X$. Neighborhoods of this form are used in
\cite[\S1]{NyS}.
\end{proof}

\begin{proposition}\label{hcwn}
$X$ is hereditarily collectionwise normal.
\end{proposition}

\begin{proof}
Let $Y$ be a subspace of $X$ and let $\{F_i:i\in I\}$ be a discrete collection of closed
sets in $Y$. Since the $F_i$ are pairwise disjoint and $|Y|\le\cc$, at most $\cc$ many of
them are nonempty, and we may assume that $I=\cc$. Let $O$ be the union of all open sets
in $X$ which meet $F_\rho$ for at most one $\rho<\cc$. Then $Y\subset O$. Let
$\cl{F_\rho}$ be the closure of $F_\rho$ in $X$. If an open set meets at most one
$F_\rho$, then it meets at most one $\cl{F_\rho}$. Hence the sets $O\cap\cl{F_\rho}$
$(\rho<\cc)$ are pairwise disjoint and form a discrete collection of closed sets in the
subspace $O$. Therefore $S=\langle O,\langle O\cap\cl{F_\rho}\rangle_{\rho<\cc}\rangle$ is
a candidate list, and the sets $U^\rho=O\setminus\bigcup_{\sigma\ne\rho}\cl{F_\sigma}$
$(\rho<\cc)$ are open. By Claim~\ref{listed}, $S=S_\xi$ for some $\xi\in H$. By
Claim~\ref{values}(1), the sets $B_\xi^\rho\cap Y$ $(\rho<\cc)$ are pairwise disjoint open
sets in $Y$, and $F_\rho\subset F_\xi^\rho\cap Y\subset B_\xi^\rho\cap Y$ for every
$\rho<\cc$.
\end{proof}

The next proposition follows from Propositions~\ref{basic} and~\ref{hcwn} (see
\cite[Remark~1 and Theorem~4]{NyW}).

\begin{proposition}\label{screen}
$X$ is hereditarily screenable.
\end{proposition}

\begin{proof}
Let $\mathcal U$ be an open cover of a subspace $Y$ of $X$. Fix an
$n<\omega$. For every $x\in L_n\cap Y$, pick an open set $G_x$ in $Y$ such
that $G_x\cap L_n=\{x\}$ and $G_x$ is contained in a member of $\mathcal U$. In
the subspace $\bigcup\{G_x:x\in L_n\cap Y\}$, the singletons $\{x\}$
$(x\in L_n\cap Y)$ form a discrete collection of closed sets. By
Proposition~\ref{hcwn}, there are pairwise disjoint open sets
$E_x$ $(x\in L_n\cap Y)$ in this subspace such that $x\in E_x$. Let
$\mathcal V_n=\{E_x\cap G_x:x\in L_n\cap Y\}$. Then
$\bigcup_{n<\omega}\mathcal V_n$ is an open refinement of $\mathcal U$, as
required.
\end{proof}

\section{Complete neighborhoods}\label{complete}

Let $x\in L_k$. If $x\in\W_n$, then $\W_k\cup\{x\}\subset\W_n$. Hence, by
\eqref{subbase}, a neighborhood base at $x$ with respect to $\T$ is given by all the sets
of the form
\[
 V_{t,Q}(x)=\bigcap_{\xi\in t}B_\xi^{f_\xi(x)}\cap Q\cap(\W_k\cup\{x\}),
\]
where $t\in[H]^{<\omega}$, $x\in O_\xi$ for every $\xi\in t$, and $x\in Q\in\mathcal Q$.
Here the intersection over $t=\varnothing$ is $X$. If we write $V_{t,Q}(x)$, then it is
understood that $t$ and $Q$ satisfy these conditions. Similarly, for every $\xi\le2^{\cc}$,
a set $U\subset X$ is $\xi$-open if and only if for every $x\in U$ there are $t\subset\xi$
and $Q$ with $V_{t,Q}(x)\subset U$. We call $V_{t,Q}(x)$ a \emph{basic neighborhood} of $x$.

\begin{definition}\label{completedef}
Let us call a basic neighborhood $V_{t,Q}(x)$ \emph{complete} if
$V_{t\cap\xi,Q}(x)\subset U_\xi^{f_\xi(x)}$ for every $\xi\in t$.
\end{definition}

The following lemma corresponds to \cite[Lemma~2.1]{B03}.

\begin{completeness}\label{completion}
Let $\zeta$ be an ordinal and let $V_{t,Q}(x)$ be a basic neighborhood with
$t\subset\zeta$. Then there are $t^*$ and $Q^*$ such that $t\subset t^*\subset\zeta$,
$Q^*\subset Q$ and $V_{t^*,Q^*}(x)$ is a complete neighborhood.
\end{completeness}

\begin{proof}
We use transfinite induction on $\zeta$. Suppose that the lemma holds for every
ordinal smaller than $\zeta$. If $t=\varnothing$, then $V_{t,Q}(x)$ is complete. Suppose
that $t\ne\varnothing$, and let $\eta=\max t$. Then $\eta<\zeta$. Since
$U_\eta^{f_\eta(x)}$ is an $\eta$-open set containing $x$, there are
$\hat t\in[H\cap\eta]^{<\omega}$ and $\hat Q\in\mathcal Q$ such that
$V_{\hat t,\hat Q}(x)\subset U_\eta^{f_\eta(x)}$. Let
$t'=(t\setminus\{\eta\})\cup\hat t$, and take a $Q'\in\mathcal Q$ with
$x\in Q'\subset Q\cap\hat Q$. Since $t'\subset\eta$, the induction hypothesis for $\eta$
gives $t''$ and $Q^*$ such that $t'\subset t''\subset\eta$, $Q^*\subset Q'$ and
$V_{t'',Q^*}(x)$ is complete. Let $t^*=t''\cup\{\eta\}$. Then
$t\subset t^*\subset\zeta$ and $Q^*\subset Q$. If $\xi\in t''$, then
$t^*\cap\xi=t''\cap\xi$, and hence
$V_{t^*\cap\xi,Q^*}(x)=V_{t''\cap\xi,Q^*}(x)\subset U_\xi^{f_\xi(x)}$. Moreover, since
$\hat t\subset t''=t^*\cap\eta$ and $Q^*\subset\hat Q$, we have
$V_{t^*\cap\eta,Q^*}(x)\subset V_{\hat t,\hat Q}(x)\subset U_\eta^{f_\eta(x)}$. Thus
$V_{t^*,Q^*}(x)$ is complete.
\end{proof}

\section{The Reflection Lemma}\label{reflection}

The following combinatorial lemma does not refer to the space $X$. It corresponds to
\cite[Reflection Lemma~3.3]{B03} and \cite[Lemma~1.1]{OY}.

\begin{reflection}\label{reflect}
Let $I$ be a set, let $e$ be a function from $I$ into $I$, and for every $\xi\in I$, let
$\mathcal A_\xi$ be a collection of finite subsets of $I$. Then every countable subset of $I$
is contained in a countable set $N\subset I$ such that the following conditions hold for
every $\xi\in N$.
\begin{enumerate}
\item $e(\xi)\in N$.
\item If $a\in\mathcal A_\xi$ and $E\subset I$ is countable, then there is an
$a'\in\mathcal A_\xi$ such that $a'\cap N=a\cap N$ and $a'\cap E\subset N$.
\end{enumerate}
\end{reflection}

\begin{proof}
For $\xi\in I$, $r\in[I]^{<\omega}$ and $D\subset I$, let $\varphi(\xi,r,D)$ be the statement
``there is an $a\in\mathcal A_\xi$ such that $r\subset a$ and $a\cap D\subset r$.'' If
$\varphi(\xi,r,D)$ is false for some countable $D\subset I$, let $D(\xi,r)$ be such a $D$.
Otherwise, let $D(\xi,r)=\varnothing$. Given a countable subset of $I$, take a countable set
$N\subset I$ containing it such that $e(\xi)\in N$ and $D(\xi,r)\subset N$ for all $\xi\in N$
and $r\in[N]^{<\omega}$.

To prove (2), let $\xi\in N$, let $a\in\mathcal A_\xi$, and let $E\subset I$ be countable.
Put $r=a\cap N$. Since $r\subset a$ and $a\cap D(\xi,r)\subset a\cap N=r$, the statement
$\varphi(\xi,r,D(\xi,r))$ is true. By the choice of $D(\xi,r)$, $\varphi(\xi,r,D)$ is true for
every countable $D\subset I$, and in particular for $D=N\cup E$. Hence there is an
$a'\in\mathcal A_\xi$ such that $r\subset a'$ and $a'\cap(N\cup E)\subset r$. Then
$a'\cap N=r=a\cap N$ and $a'\cap E\subset r\subset N$.
\end{proof}

One can also take $N=I\cap\mathcal M$ for a suitable countable elementary submodel
$\mathcal M$, as in \cite{B03}.

\section{Homogeneity}\label{homogeneity}

Recall that notions such as open and meager refer to the usual topology $\R$ of the Cantor
space.

\begin{definition}\label{homogeneous}
Let $\beta<\cc$ and $\xi\in H$. We say that $\beta$ is \emph{$\xi$-homogeneous} if every
nonempty open set contains a nonempty open set $G$ such that
$(C_\beta\cap G)\setminus B_\xi^\rho$ is meager for some $\rho<\cc$.
\end{definition}

\begin{homogeneity}\label{homlemma}
Let $H'$ be a countable subset of $H$ such that $O_\xi=X$ for every $\xi\in H'$. Then there is
a $\beta<\cc$ which is $\xi$-homogeneous for every $\xi\in H'$.
\end{homogeneity}

The Homogeneity Lemma corresponds to \cite[Main Lemma~3.1]{B03}. The rest of this section
is devoted to its proof. Fix an $H'$ as in the lemma. For every $\xi\in H$ and $x\in
O_\xi$, by the Completeness Lemma~\ref{completion} applied to $t=\{\xi\}$ and
$\zeta=\xi+1$, we fix a complete neighborhood $V_{t_\xi(x),Q_\xi(x)}(x)$ such that $\max
t_\xi(x)=\xi$. Let $I=H\cup(H\times\cc)\cup(\omega\times\mathcal Q)$. We may assume
that these three sets are pairwise disjoint. If $x\in O_\xi\cap L_k$, let
\[
 a_\xi(x)=t_\xi(x)\cup\{\langle\eta,f_\eta(x)\rangle:\eta\in t_\xi(x)\}
 \cup\{\langle k,Q_\xi(x)\rangle\}.
\]
This is a finite subset of $I$. For $\xi\in H$, let $\mathcal A_\xi=\{a_\xi(x):x\in O_\xi\}$
and $e(\xi)=\langle\xi,0\rangle$. For $\xi\in I\setminus H$, let
$\mathcal A_\xi=\varnothing$ and $e(\xi)=\xi$. Let $N$ be a countable set as in the Reflection
Lemma~\ref{reflect} with $H'\cup(\omega\times\mathcal Q)\subset N$. Let $M=H\cap N$, and let
$\Gamma_\xi=\{\rho<\cc:\langle\xi,\rho\rangle\in N\}$ for every $\xi\in M$. Then $M$ and the
sets $\Gamma_\xi$ are countable, $H'\subset M$, and $0\in\Gamma_\xi$ for every $\xi\in M$.
Moreover, if $\xi\in M$, $y\in O_\xi$ and $E\subset I$ is countable, then there is an
$x\in O_\xi$ such that $a_\xi(x)\cap N=a_\xi(y)\cap N$ and $a_\xi(x)\cap E\subset N$. Since
$\omega\times\mathcal Q\subset N$, the following conditions hold for such an $x$.
\begin{enumerate}[label=\textup{($\mathrm{R}_{\arabic*}$)}]
\item $x$ and $y$ are on the same level, $Q_\xi(x)=Q_\xi(y)$ and
$t_\xi(x)\cap M=t_\xi(y)\cap M$.
\item For every $\eta\in t_\xi(x)\cap M$, if $f_\eta(x)\in\Gamma_\eta$ or
$f_\eta(y)\in\Gamma_\eta$, then $f_\eta(x)=f_\eta(y)$.
\item $a_\xi(x)\cap E\subset N$.
\end{enumerate}

Let $K\subset X$. We say that $K$ is \emph{large} in a nonempty open set $G$ if $(K\cap
G')\setminus\W_m$ is nonmeager for every nonempty open set $G'\subset G$ and every
$m<\omega$. We say that $K$ is \emph{small} if it is not large in any nonempty open set,
that is, if every nonempty open set contains a nonempty open set $G'$ such that $(K\cap
G')\setminus\W_m$ is meager for some $m<\omega$. Hence meager sets are small, and
so are subsets of small sets and unions of finitely many small sets. If $K$ is large in $G$
and $A$ is small, then $K\setminus A$ is large in $G$. Indeed, if $G'\subset G$ is a nonempty
open set and $m<\omega$, then there are a nonempty open set $G''\subset G'$ and an $m'\ge m$
such that $(A\cap G'')\setminus\W_{m'}$ is meager, while $(K\cap G'')\setminus\W_{m'}$ is
nonmeager.
Every $C_\beta$ is large in $X$, since $X_{\beta,m}\subset C_\beta\setminus\W_m$ for every
$m<\omega$.

In \cite{B03}, $\beta$ is found first, and its properties are reflected afterwards. Here, we
first define a continuous function $g_\xi$ from an open subset of $X$ into the discrete space
$\Gamma_\xi$ for every $\xi\in M$. Then we find a $\beta$ such that, for every $\xi\in M$,
$z\in B_\xi^{g_\xi(z)}$ for all $z\in C_\beta\cap\dom(g_\xi)$ outside a meager set.

The function $g_\xi$ is defined by induction on $\xi\in M$. Suppose that $g_\eta$ has been
defined for every $\eta\in M\cap\xi$. Let
\begin{equation}\label{K}
 K_\xi=\{z\in O_\xi:z\in B_\eta^{g_\eta(z)}\text{ for every }\eta\in M\cap\xi\text{ with }
 z\in\dom(g_\eta)\}.
\end{equation}
Let $\mathcal G_\xi$ be a maximal pairwise disjoint collection of nonempty open sets $G$ for
which there are $K\subset K_\xi$ and $\rho\in\Gamma_\xi$ such that $K$ is large in $G$ and
$K\cap B_\xi^\sigma$ is small for every $\sigma\in\Gamma_\xi\setminus\{\rho\}$. For every
$G\in\mathcal G_\xi$, fix such $K$ and $\rho$, and let $g_\xi(z)=\rho$ for every $z\in G$. Thus
$\dom(g_\xi)=\bigcup\mathcal G_\xi$.

\begin{lemma}\label{smalllemma}
The set $K_\xi\setminus\dom(g_\xi)$ is small for every $\xi\in M$.
\end{lemma}

\begin{proof}
Suppose indirectly that $K=K_\xi\setminus\dom(g_\xi)$ is large in a nonempty open set $G$. If,
for some $\rho\in\Gamma_\xi$, the set $K\cap B_\xi^\rho$ is large in some nonempty open set,
then replace $K$ with $K\cap B_\xi^\rho$ and $G$ with this open set. If there is no such $\rho$,
then let $\rho=0$. In both cases, $K\cap B_\xi^\sigma$ is small for every
$\sigma\in\Gamma_\xi\setminus\{\rho\}$. Since $K$ is large in $G$ and
$K\cap\dom(g_\xi)=\varnothing$, we have $G\cap\dom(g_\xi)=\varnothing$. Hence $G$ can be added to
$\mathcal G_\xi$, which contradicts the maximality of $\mathcal G_\xi$.
\end{proof}

\begin{lemma}\label{point}
Let $\xi\in M$, let $G\in\mathcal Q$ be contained in a member of $\mathcal G_\xi$, and let
$\rho$ be the value of $g_\xi$ on $G$. Let $m<\omega$, and let $E\subset I$ be finite. Then there
are $x\in O_\xi\setminus\W_m$ and $P\in\mathcal Q$ with $P\subset G\cap Q_\xi(x)$ such that the
following conditions hold.
\begin{enumerate}
\item For every $\eta\in t_\xi(x)\cap M\cap\xi$, either $P\subset\dom(g_\eta)$ and $g_\eta$ has
the constant value $f_\eta(x)$ on $P$, or $\eta\notin E$ and $P\cap\dom(g_\eta)=\varnothing$.
\item $t_\xi(x)\cap E\subset M$.
\item If $\langle\xi,f_\xi(x)\rangle\in E$, then $f_\xi(x)=\rho$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $K$ be the set fixed for the member of $\mathcal G_\xi$ which contains $G$. Then
$K\subset K_\xi$, $K$ is large in $G$, and $K\cap B_\xi^\sigma$ is small for every
$\sigma\in\Gamma_\xi\setminus\{\rho\}$.
If $\eta\in M\cap\xi$, then $K\cap O_\eta\subset K_\eta$, and hence
$(K\cap O_\eta)\setminus\dom(g_\eta)$ is small by Lemma~\ref{smalllemma}. If we remove from $K$
the finitely many such sets with $\langle\xi,\sigma\rangle\in E$ or $\eta\in E$, then the
remaining set is still large in $G$. Hence we can pick a $y\in(K\cap G)\setminus\W_m$ such that
\begin{align}
&\text{if }\eta\in E\cap M\cap\xi\text{ and }y\in O_\eta,\text{ then }y\in\dom(g_\eta);
 \label{y1}\\
&\text{if }\sigma\in\Gamma_\xi\setminus\{\rho\}\text{ and }\langle\xi,\sigma\rangle\in E,
 \text{ then }f_\xi(y)\ne\sigma. \label{y2}
\end{align}
Since $M$ is countable and the boundary of an open set is nowhere dense, we may also assume
that $y$ is not on the boundary of $\dom(g_\eta)$ for any $\eta\in M\cap\xi$.

Take an $x\in O_\xi$ which satisfies $(\mathrm{R}_1)$, $(\mathrm{R}_2)$ and $(\mathrm{R}_3)$ for
these $\xi$, $y$ and $E$. By $(\mathrm{R}_1)$, we have $x\notin\W_m$. Condition (2) follows from
$(\mathrm{R}_3)$. If $\langle\xi,f_\xi(x)\rangle\in E$, then $f_\xi(x)\in\Gamma_\xi$ by
$(\mathrm{R}_3)$, and $f_\xi(y)=f_\xi(x)$ by $(\mathrm{R}_2)$. Hence $f_\xi(x)=\rho$ by
\eqref{y2}. Thus (3) holds.

Let $\eta\in t_\xi(x)\cap M\cap\xi$. By $(\mathrm{R}_1)$, $\eta\in t_\xi(y)$, and hence
$y\in O_\eta$. If $y\in\dom(g_\eta)$, then $f_\eta(y)=g_\eta(y)\in\Gamma_\eta$ by \eqref{K}, and
hence $f_\eta(x)=g_\eta(y)$ by $(\mathrm{R}_2)$. If $y\notin\dom(g_\eta)$, then $\eta\notin E$ by
\eqref{y1}, and $y$ has a neighborhood disjoint from $\dom(g_\eta)$. Since
$y\in G\cap Q_\xi(y)=G\cap Q_\xi(x)$ and $t_\xi(x)$ is finite, there is a $P\in\mathcal Q$ such
that $y\in P\subset G\cap Q_\xi(x)$ and (1) holds.
\end{proof}

\begin{proof}[Conclusion of the proof of the Homogeneity Lemma]
Let $\langle\langle\xi_j,G_j,m_j\rangle\rangle_{j<\omega}$ list all triples
$\langle\xi,G,m\rangle$ such that $\xi\in M$, $G\in\mathcal Q$ is contained in a member of
$\mathcal G_\xi$, and $m<\omega$, mentioning each infinitely many times. (If there are no
such triples, then $\dom(g_\xi)=\varnothing$ for every $\xi\in M$. In this case, every
$\beta<\cc$ satisfies Claim~2 below, and only the last paragraph of the proof is needed.)
By induction on $j$, we choose $x_j$ and $P_j$ as in Lemma~\ref{point} for $\xi=\xi_j$,
$G=G_j$, $m=m_j$ and $E=E_j$, where $E_j=\bigcup_{\ell<j}a_{\xi_\ell}(x_\ell)$. Let
$t_j=t_{\xi_j}(x_j)\cap\xi_j$ and $D=M\cup\bigcup_{j<\omega}t_j$.

For every $\eta\in D$, let $h_\eta$ be the union of all the constant functions
$P_j\times\{f_\eta(x_j)\}$ with $\eta\in t_j$ and, if $\eta\in M$, of $g_\eta$. We show that
$h_\eta$ is a function. Let $\eta\in t_j$ and $z\in P_j$. If $\eta\in M$ and
$z\in\dom(g_\eta)$, then $g_\eta(z)=f_\eta(x_j)$ by Lemma~\ref{point}(1). If $\ell<j$,
$\eta\in t_\ell$ and $z\in P_\ell$, then $\eta\in E_j$, and hence $\eta\in M$ and
$z\in\dom(g_\eta)$ by Lemma~\ref{point}(2) and~(1). Therefore
$f_\eta(x_\ell)=g_\eta(z)=f_\eta(x_j)$. Thus $h_\eta$ is a function, and it is a continuous
function from an open subset of $X$ into the discrete space $\cc$.

Since $D$ is a countable subset of $H$, by Claim~\ref{distinct} there is an
$A\in[X]^\omega$ such that $S_\eta\rest A\ne S_\zeta\rest A$ for all distinct
$\eta,\zeta\in D$. Define $d$ by $\dom(d)=\{S_\eta\rest A:\eta\in D\}$ and
$d(S_\eta\rest A)=h_\eta$. Then $\langle A,d\rangle$ is a control pair. Fix a
$\beta<\cc$ such that $\langle A_\beta,d_\beta\rangle=\langle A,d\rangle$. By
Claim~\ref{values}(2),
\begin{equation}\label{take}
 \text{if }\eta\in D,\ z\in C_\beta\cap\dom(h_\eta)\text{ and }
 z\in U_\eta^{h_\eta(z)},\text{ then }z\in B_\eta^{h_\eta(z)} .
\end{equation}

\inclaim{Claim 1.} $C_\beta\cap P_j\cap\W_{m_j}\subset U_{\xi_j}^{f_{\xi_j}(x_j)}$ for
every $j<\omega$.

\inproof{Proof of Claim 1.} Let $z\in C_\beta\cap P_j\cap\W_{m_j}$. Put $x=x_j$,
$\xi=\xi_j$, $t=t_\xi(x)$ and $Q=Q_\xi(x)$, and let $x\in L_k$. Then
$z\in P_j\subset Q$, and $z\in\W_k$ since $m_j\le k$. We show by induction on $\eta$
that $z\in B_\eta^{f_\eta(x)}$ for every $\eta\in t\cap\xi$. Suppose that
$\eta\in t\cap\xi$ and $z\in B_\zeta^{f_\zeta(x)}$ for every $\zeta\in t\cap\eta$.
Then $z\in V_{t\cap\eta,Q}(x)\subset U_\eta^{f_\eta(x)}$, since $V_{t,Q}(x)$ is
complete. Since $h_\eta(z)=f_\eta(x)$, we have $z\in B_\eta^{f_\eta(x)}$ by
\eqref{take}. Hence $z\in V_{t\cap\xi,Q}(x)\subset U_\xi^{f_\xi(x)}$, since
$V_{t,Q}(x)$ is complete.

\inclaim{Claim 2.} For every $\xi\in M$, the set
$\{z\in C_\beta\cap\dom(g_\xi):z\notin B_\xi^{g_\xi(z)}\}$ is meager.

\inproof{Proof of Claim 2.} Let $m<\omega$, and let
$Y=\{z\in C_\beta\cap\dom(g_\xi)\cap\W_m:z\notin B_\xi^{g_\xi(z)}\}$. It suffices
to show that $Y$ is nowhere dense. Since $Y\subset\dom(g_\xi)=\bigcup\mathcal G_\xi$, it is
enough to show that every $G\in\mathcal Q$ which is contained in a member of $\mathcal G_\xi$
contains a member of $\mathcal Q$ disjoint from $Y$. Let $\rho$ be the value of $g_\xi$ on $G$.
Take a $j<\omega$ such that $\langle\xi_j,G_j,m_j\rangle=\langle\xi,G,m\rangle$. Since
$P_j\in\mathcal Q$ and $P_j\subset G$, there is an $\ell>j$ such that
$\langle\xi_\ell,G_\ell,m_\ell\rangle=\langle\xi,P_j,m\rangle$. Then
$P_\ell\subset P_j\subset G$. Let $z\in C_\beta\cap P_\ell\cap\W_m$. By Claim~1,
$z\in U_\xi^{f_\xi(x_j)}\cap U_\xi^{f_\xi(x_\ell)}$. If $f_\xi(x_\ell)=f_\xi(x_j)$, then
$\langle\xi,f_\xi(x_\ell)\rangle\in a_\xi(x_j)\subset E_\ell$, and hence $f_\xi(x_\ell)=\rho$ by
Lemma~\ref{point}(3). If $f_\xi(x_\ell)\ne f_\xi(x_j)$, then $z$ belongs to all the
$U_\xi^\sigma$. In both cases, $z\in U_\xi^\rho$. Since $h_\xi(z)=g_\xi(z)=\rho$, we have
$z\in B_\xi^\rho$ by \eqref{take}. Thus $P_\ell\cap Y=\varnothing$.

\smallskip
Let $\xi\in H'$. Since $O_\xi=X$ and $M$ is countable, $C_\beta\setminus K_\xi$ is meager by
Claim~2, and hence $C_\beta\cap K_\xi$ is large in $X$. Since $K_\xi\setminus\dom(g_\xi)$ is small
by Lemma~\ref{smalllemma}, $C_\beta\cap K_\xi\cap\dom(g_\xi)$ is also large in $X$. In
particular, $\dom(g_\xi)$ meets every nonempty open set. Therefore every nonempty open set contains a
nonempty open set $G$ on which $g_\xi$ has a constant value $\rho$, and
$(C_\beta\cap G)\setminus B_\xi^\rho$ is meager by Claim~2. Thus $\beta$ is $\xi$-homogeneous.
\end{proof}

\section{\texorpdfstring{$X$}{X} is not countably paracompact}\label{end}

If $x\in\W_n\cap L_k$, then $\W_k\cup\{x\}\subset\W_n$. Hence
$\langle\W_n\rangle_{n<\omega}$ is an increasing sequence of $\T$-open sets with
$\bigcup_{n<\omega}\W_n=X$.

\begin{proposition}\label{notpropertyd}
The space $X$ does not have property D.
\end{proposition}

\begin{proof}
Let $Z_n\subset\W_n$ $(n<\omega)$ be $\T$-closed sets. We show that
$\bigcup_{n<\omega}Z_n\ne X$. For every $n<\omega$, consider the candidate list
$\langle X,\langle F^\rho\rangle_{\rho<\cc}\rangle$ with $F^0=Z_n$, $F^1=X\setminus\W_n$ and
$F^\rho=\varnothing$ for $1<\rho<\cc$. Then $U^0=\W_n$, $U^1=X\setminus Z_n$ and
$U^\rho=\W_n\setminus Z_n$ for $1<\rho<\cc$. Since these sets are $\T$-open, by
Claim~\ref{listed} there is a $\xi_n\in H$ such that $S_{\xi_n}$ is this candidate list. By the
Homogeneity Lemma~\ref{homlemma}, there is a $\beta<\cc$ which is $\xi_n$-homogeneous for
every $n<\omega$. It suffices to show that $C_\beta\cap Z_n$ is meager for every $n<\omega$.
For then $C_\beta\cap\bigcup_{n<\omega}Z_n$ is meager, while $C_\beta$ is nonmeager.

Fix an $n<\omega$. Every nonempty open set contains a nonempty open set $G$ such that
$(C_\beta\cap G)\setminus B_{\xi_n}^\rho$ is meager for some $\rho<\cc$. If $\rho\ne1$, then
$B_{\xi_n}^\rho\subset U_{\xi_n}^\rho\subset\W_n$, and hence $X_{\beta,n}\cap G$ is a subset of
this meager set, which contradicts the choice of $X_{\beta,n}$. Thus $\rho=1$. Since
$B_{\xi_n}^1\subset U_{\xi_n}^1=X\setminus Z_n$, $C_\beta\cap Z_n\cap G$ is meager. Therefore the
union of all $G\in\mathcal Q$ such that $C_\beta\cap Z_n\cap G$ is meager is a dense open set.
Hence $C_\beta\cap Z_n$ is meager, since $\mathcal Q$ is countable.
\end{proof}

The space $X$ is normal by Proposition~\ref{hcwn}. Therefore, by Theorem~\ref{dowker} and
Proposition~\ref{notpropertyd}, $X$ is not countably paracompact. Since $|X|=\cc$, the Main
Theorem follows from Propositions~\ref{basic}, \ref{hcwn} and~\ref{screen}.

\subsection*{Lean formalization}
The ancillary files contain a formal proof of the Main Theorem in Lean~4.22.0 with
Mathlib. In the namespace \texttt{CantorDowker}, \texttt{exists\_topology\_hcwn} gives
the topology on $2^\omega$ and \texttt{mainStatement\_continuum} gives the Main Theorem.
The formal proof follows Sections~\ref{construct}--\ref{end}. Minor differences are listed
in \texttt{CantorDowker.lean}. A separate file proves that $X\times[0,1]$ is not normal
(cf.\ \cite[Theorem~4]{D}). The formalization is in Lean's type theory and does not cover
the earlier constructions or Dowker's general product theorem.

\subsection*{Use of AI}
Claude Opus~5.6 and OpenAI's GPT-6.3~Astra (Codex) were used for the literature
search, the construction and the proofs, the writing of the paper and
the Lean formalization. Additional Claude sessions reviewed the proofs
and compared the manuscript with the formal statements.

\end{document}